\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Global stability and sharp local coefficients for Steklov eigenvalue products},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Global stability and sharp local coefficients for Steklov eigenvalue products}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par
     \vskip 6pt}
  \endgroup}
\makeatother
\date{}
\begin{document}
\begin{abstract}
Building on the known qualitative fixed-volume product inequality, we prove a dimension- and tension-independent quadratic stability inequality for the product of the first $n$ positive fourth-order Steklov eigenvalues and for the ordinary Steklov spectrum on bounded connected smooth Euclidean domains. The exponent two is optimal. Near a ball we establish the full second-order spherical-harmonic expansion uniformly over the normalized tension parameter, and identify its sharp radial $L^2$ stability coefficient.
\end{abstract}
\maketitle
\section{Introduction}
Steklov eigenvalues express the variational energy required to prescribe boundary data, and their extremal inequalities relate boundary spectral information to the geometry of the underlying domain. For a fourth-order energy the Hessian supplies an additional shape-dependent contribution, but affine functions have vanishing Hessian; consequently low-lying spectral products can be controlled by the geometry of boundary moments. This links the fourth-order problem to ordinary Steklov variational inequalities and motivates looking for a quantitative form of the fixed-volume comparison. The global question is to bound how far an almost extremal domain can depart from a ball, while the local question is to resolve the precise loss in each deformation mode, including the splitting of the multiple first eigenvalue.

Let \(\Omega\subset\mathbb R^n\), \(n\ge2\), be a bounded connected smooth domain, and let \(\tau>0\). Write \(V=|\Omega|=\omega_nR^n\), where \(\omega_n\) is the volume of the unit ball. The fourth-order Steklov eigenvalues are the variational eigenvalues of
\[
 a_\tau(v,v)=\int_\Omega (|D^2v|^2+\tau|\nabla v|^2)\,dx,
 \qquad b(v,v)=\int_{\partial\Omega}v^2\,dA,\quad v\in H^2(\Omega).
\]
We number the positive eigenvalues \(\lambda_{1,\tau}\le\lambda_{2,\tau}\le\cdots\), with multiplicities, omitting the constant zero mode. Nonzero functions with zero boundary trace have infinite Rayleigh quotient and do not contribute to the finite spectrum. We use \(\sigma_j\) for the ordinary Steklov eigenvalues, obtained with the Dirichlet energy on \(H^1(\Omega)\).

Fang and Xia \cite[Conjecture~3.2]{FX} raised the fixed-volume product comparison for the first \(n\) positive fourth-order eigenvalues. Zhang, Tang and Li \cite[Theorem~2.4]{ZTL} subsequently proved the sharp lower determinant bound for the boundary inertia matrix and obtained the ordinary Steklov product inequality. For the fourth-order problem, the same affine tests have energy matrix \(\tau V I\), so their determinant estimate already implies the qualitative comparison \(\prod_{i=1}^n\lambda_{i,\tau}\le\tau^n\omega_n/V\) and the ball equality case. We take that established qualitative result as the starting point, not as a new solution of the conjecture. Our contribution is a global exponential-form quadratic stability estimate, independent of dimension and tension, and a uniform local expansion which includes the full complementary-mode correction to the first spectral cluster.

Let \(b_\Omega=|\partial\Omega|^{-1}\int_{\partial\Omega}x\,dA\) and
\[
 \alpha_b=\frac{|\Omega\triangle B_R(b_\Omega)|}{V},
 \qquad \alpha_F=\inf_{z\in\mathbb R^n}\frac{|\Omega\triangle B_R(z)|}{V}.
\]
For the two spectra, respectively, define the normalized products
\[
 \mathcal P_\tau=\frac{V}{\tau^n\omega_n}\prod_{i=1}^n\lambda_{i,\tau},
 \qquad \mathcal P_0=\frac{V}{\omega_n}\prod_{i=1}^n\sigma_i.
\]
\begin{theorem}\label{thm:global}
For either normalized product \(\mathcal P\),
\[
 \mathcal P\le \exp\left(-\frac{\alpha_b^2}{11+2\sqrt6}\right)
 \le \exp(-\alpha_b^2/16).
\]
The same estimates hold with \(\alpha_F\) in place of \(\alpha_b\). In particular, \(\mathcal P=1\) if and only if \(\Omega\) is a ball. For fixed \(n,\tau,V\) (or \(n,V\) in the ordinary case), neither exponent two can be replaced by a smaller positive exponent with a positive constant.
\end{theorem}

For the local result, normalize \(\Omega\) by translating its boundary centroid to zero and dilating by \(R^{-1}\). Assume that its boundary is \(r(\theta)=1+u(\theta)\), for \(\theta\in S^{n-1}\), with \(\epsilon=\|u\|_{C^2}\) small. The volume and boundary-centroid constraints are exact. All spherical norms below are with respect to probability measure. Put \(\kappa=1/(\tau R^2)\) for the fourth-order problem and \(\kappa=0\) for the ordinary problem. We write \(\beta_j(\kappa)\) for the eigenvalue on the unit ball carried by spherical harmonics of degree \(j\) for the energy \(\int(|\nabla v|^2+\kappa|D^2v|^2)\). The ball estimates in Section~\ref{sec:ball} separate the first-harmonic cluster from the complementary modes.
\begin{theorem}\label{thm:local}
Set \(D=-\log\mathcal P\), \(\mathcal H^2=\|u\|_2^2+\|\nabla_Su\|_2^2\), and let \(u_l\) denote the degree-\(l\) spherical-harmonic projection of \(u\). Then, uniformly for \(\kappa\ge0\),
\[
 D=\sum_{l\ge2}d_l(\kappa)\|u_l\|_2^2+O_n(\epsilon \mathcal H^2),
\]
where \(\Lambda_l=l(l+n-2)\) and
\begin{align}
 d_l={}&\frac n2(n+1+\Lambda_l)
 -\mathbf1_{l=2}\frac{n(n+1)^2}{n+2}\notag\\
 &+\frac{n}{2l+n-2}\left[
 \mathbf1_{l\ge3}\frac{l(l+n-1)^2}{\beta_{l-1}-1}
 +\frac{(l-1)^2(l+n-2)}{\beta_{l+1}-1}\right].\label{eq:dl}
\end{align}
The convention is to omit the term multiplied by \(\mathbf1_{l\ge3}\) when \(l=2\), since \(\beta_1-1=0\). In particular,
\[
 D\ge \left[\frac{n^2}{2(n+2)}
       \left(n+3+\frac{2}{\beta_3(\kappa)-1}\right)
                -C_n\epsilon\right]\|u\|_2^2.
\]
The coefficient of \(\|u\|_2^2\) in the limit \(\epsilon\to0\) is optimal for each \(\kappa\ge0\), and the remainder bound is uniform over this parameter range.
\end{theorem}

Section~\ref{sec:moments} proves a quantitative boundary-moment estimate and uses it in the coordinate min--max comparison. Section~\ref{sec:ball} computes the ball trace energies with their uniform spectral gap. Section~\ref{sec:cluster} reduces the multiple eigenvalue cluster to its Schur complement without choosing perturbed eigenvectors. Section~\ref{sec:expansion} computes the affine determinant and complementary-mode contribution, and Section~\ref{sec:sharp} identifies the optimal local coefficient and proves sharpness of the global exponent.

\section{Boundary moments and ellipsoidal deviation}\label{sec:moments}
We first estimate boundary moments on bounded Lipschitz domains. In this section \(\Omega\) is bounded Lipschitz, with volume \(V=\omega_nR^n\), and an arbitrary origin has been chosen. Write \(B=B_R(0)\).
\begin{lemma}\label{lem:p}
Let \(S\) be positive definite symmetric with \(\det S=1\), \(t=\operatorname{tr}S/n\), \(p>1\), \(d=n+p-1\), and \(T=S^{1+1/d}\). If \(\delta=|T\Omega\triangle B|/V\), then
\begin{equation}\label{eq:p}
 \frac{\int_{\partial\Omega}|Sx|^p\,dA}{nVR^{p-1}}
 \ge t^{n/d}\left[(1+\delta/2)^{d/n}+(1-\delta/2)^{d/n}-1\right].
\end{equation}
\end{lemma}
\begin{proof}
Set \(y=Sx\), \(\theta=y/|y|\) for \(y\ne0\), and \(F(x)=|y|^{p-1}y\). This field is continuously differentiable, including at \(y=0\), since \(p>1\). The weighted arithmetic--geometric mean inequality gives
\[
 \operatorname{div}F
 =|y|^{p-1}[\operatorname{tr}S+(p-1)\theta^t S\theta]
 \ge d\,t^{n/d}|y|^{p-1}(\theta^tS\theta)^{(p-1)/d}.
\]
Since \(2/d\le1\), concavity in an eigenbasis of \(S\) gives
\[
 |S^{1/d}y|^2=|y|^2\theta^t S^{2/d}\theta
 \le |y|^2(\theta^tS\theta)^{2/d}.
\]
Consequently \(\operatorname{div}F\ge d\,t^{n/d}|Tx|^{p-1}\). The boundary flux is at most \(\int_{\partial\Omega}|Sx|^p\,dA\). Applying the divergence theorem and the volume-preserving change of variables \(Tx\) gives the lower bound \(d\,t^{n/d}\int_{T\Omega}|x|^{p-1}\,dx\).
The volume removed from \(B\) and the volume added outside \(B\) are both \(V\delta/2\). Because \(|x|^{p-1}\) increases with \(|x|\), the integral over the removed portion is at most the integral over the inner shell next to \(\partial B\) of that volume, and the integral over the added portion is at least that over the adjacent outer shell of the same volume. The two shell radii are \(R(1\pm\delta/2)^{1/n}\). Since \(d\int_{r_1}^{r_2}r^{p-1}n\omega_n r^{n-1}\,dr=n\omega_n(r_2^d-r_1^d)\), radial integration yields \eqref{eq:p}.
\end{proof}

\begin{lemma}[Quantitative determinant estimate]\label{lem:detmoment}
For the boundary inertia matrix \(M=\int_{\partial\Omega}xx^t\,dA\), define \(Q=(\det M)^{1/n}/(VR)\) and let \(t,\delta\) be the quantities from Lemma~\ref{lem:p} associated with \(S=(\det M)^{1/(2n)}M^{-1/2}\), \(p=2\). Then \eqref{eq:moment} holds, in particular \(Q\ge1\).
\end{lemma}
\begin{proof}
Let \(M=\int_{\partial\Omega}xx^t\,dA\). This matrix is positive definite: for any vector \(v\), the divergence theorem yields
\[
 \int_{\partial\Omega}(v\cdot x)(v\cdot\nu)\,dA=V|v|^2,
\]
so \(v^tMv=0\) forces \(v=0\). Define
\[
 S=(\det M)^{1/(2n)}M^{-1/2},\qquad
 Q=\frac{(\det M)^{1/n}}{VR}.
\]
Since \(S^2=(\det M)^{1/n}M^{-1}\),
\[
 \int_{\partial\Omega}|Sx|^2\,dA
 =\operatorname{tr}(S^2M)=n(\det M)^{1/n}.
\]
The left side of \eqref{eq:p} in Lemma~\ref{lem:p} at \(p=2\) (\(d=n+1\)) is therefore \(Q\). The inequality
\[
 (1+h)^a+(1-h)^a-1\ge1+a(a-1)h^2
 \quad(0\le h\le1,\ a=1+1/n)
\]
follows by integrating the second derivative, which is at least \(2a(a-1)\) by convexity of \(s^{a-2}\). Substituting \(h=\delta/2\) and taking logarithms gives the first inequality below. The chord bound for the concave function \(s\mapsto\log(1+(n+1)s/n^2)\) for \(s=\delta^2/4\in[0,1]\) gives the second inequality:
\begin{align}
 n\log Q&\ge \frac{n^2}{n+1}\log t+
 n\log\left(1+\frac{n+1}{4n^2}\delta^2\right)\notag\\
 &\ge\frac{n^2}{n+1}\log t+\frac{\delta^2}{4}n\log\left(1+\frac1n+\frac1{n^2}\right)\notag\\
 &\ge\frac{n^2}{n+1}\log t+\frac{\delta^2}{4}.\label{eq:moment}
\end{align}
For the last inequality we used \(\log(1+x+x^2)\ge x\) on \([0,1]\), since its derivative minus one is \(x(1-x)/(1+x+x^2)\), with \(x=1/n\). Dropping both nonnegative terms recovers the determinant lower bound.
\end{proof}

\begin{lemma}\label{lem:ellipse}
For the quantity \(Q\) of Lemma~\ref{lem:detmoment} and any origin,
\[
 \left(\frac{|\Omega\triangle B|}{V}\right)^2
 \le (11+2\sqrt6)n\log Q.
\]
\end{lemma}
\begin{proof}
For a positive definite \(A\) of determinant one, the map \(\theta\mapsto A\theta/|A\theta|\) pushes spherical probability measure \(\eta\) to density \(\rho(\theta)=|A^{-1}\theta|^{-n}\) times \(\eta\). Indeed, the cone of directions in \(AB\) has normalized volume given by this density, by polar integration, and its inverse image in \(B\) has equal volume. Substituting \(\omega=A\theta/|A\theta|\) gives \(\rho(\omega)=|A\theta|^n\). Consequently polar integration gives
\[
 \frac{|AB\triangle B|}{V}=\int|\rho-1|\,d\eta,\qquad
 \int\rho\log\rho\,d\eta=n\int\log|A\theta|\,d\eta
 \le \frac n2\log\frac{\operatorname{tr}(A^2)}n.
\]
The last step is Jensen's inequality and \(\int\theta\theta^t\,d\eta=I/n\). If \(A=S^\gamma\), \(0<2\gamma\le1\), the right-hand side is at most \(n\gamma\log t\), by concavity of \(x^{2\gamma}\).

The entropy inequality \(\|\rho-1\|_{L^1(\eta)}^2\le2\int\rho\log\rho\,d\eta\) follows by partitioning into \(\{\rho>1\}\) and its complement and applying Jensen on each part. For the resulting two-point entropy, with reference first mass \(q\), the function \(p\log(p/q)+(1-p)\log((1-p)/(1-q))\) has second derivative \(1/p+1/(1-p)\ge4\), and value and derivative zero at \(q\). The first mass changes by half the \(L^1\) distance. The endpoint cases follow by continuity.

Let \(\alpha=|\Omega\triangle B|/V\). Decomposing \(T=S^{1/2}S^{1/2}S^{1/(n+1)}\) into three volume-preserving factors, each with exponent in \((0,1/2]\), three applications of the triangle inequality, followed by the preceding entropy estimate, yield
\[
 \alpha\le\delta+\left(2+\sqrt{\frac2{n+1}}\right)\sqrt{n\log t}.
\]
Using \eqref{eq:moment} and Cauchy's inequality now gives
\[
 \alpha^2\le
 \left[4+\left(2\sqrt{\frac{n+1}n}+\sqrt{\frac2n}\right)^2\right] n\log Q
 \le(11+2\sqrt6)n\log Q.
\]
The bracket is decreasing in \(n\ge2\) and equals \(11+2\sqrt6\) at \(n=2\).
\end{proof}

\begin{proof}[Proof of the global estimate in Theorem~\ref{thm:global}]
Take the origin to be \(b_\Omega\). On the \(n\)-dimensional space of centered coordinate functions the boundary mass matrix is \(M\), and the fourth-order energy matrix is \(K=\tau VI\) (ordinary energy: \(VI\)). The coordinate functions are boundary-orthogonal to constants. The min--max principle, applied to each span of the first \(i\) generalized eigenvectors of the pair \((K,M)\), gives
\[
 \frac{(VR)^n}{\det K}\prod_{i=1}^n\lambda_i
 \le\frac{(VR)^n}{\det M}=Q^{-n}
 \le\exp[-\alpha_b^2/(11+2\sqrt6)].
\]
Here \(\lambda_i\) denotes the relevant positive variational values. Lemma~\ref{lem:ellipse} supplies the final inequality. Equality with one forces \(\alpha_b=0\), so \(|\Omega\triangle B_R(b_\Omega)|=0\). Openness shows that each set is contained in the closure of the other, since a point outside the other closure would admit a positive-volume ball in the difference. Both smooth domains equal the interiors of their closures, giving \(\Omega=B_R(b_\Omega)\). On the ball the first \(n\) positive eigenvalues are indeed \(\tau/R\), respectively \(1/R\), as follows also from the next section. The sharpness of the exponent is proved in Section \ref{sec:sharp}.
\end{proof}

\section{The ball spectrum and its boundary energy}\label{sec:ball}
On the normalized ball \(B_1\) write \(a_0(v)=\int_{B_1}(|\nabla v|^2+\kappa|D^2v|^2)\,dx\), on \(H^2/\mathbb R\) if \(\kappa>0\) and \(H^1/\mathbb R\) otherwise. Let \(Y_j\) be a spherical harmonic of degree \(j\ge1\). The minimizer of \(a_0\) with trace \(Y_j\), modulo constants, yields the degree-\(j\) trace energy \(\beta_j\int_SY_j^2\,dA\). We establish the spectral decomposition and its explicit coefficients.

The Dirichlet principle and harmonic extension give \(\beta_j\ge j\), with equality when \(\kappa=0\). The trial function \(r^jY_j\) gives the upper bound
\begin{equation}\label{eq:betabound}
 j\le\beta_j\le j+\kappa j(j-1)(2j+n-2).
\end{equation}
Indeed \(\int_{B_1}|\nabla(r^jY_j)|^2\,dx=j\int_SY_j^2\,dA\). Moreover \(\Delta|\nabla(r^jY_j)|^2=2|D^2(r^jY_j)|^2\), and the divergence theorem and degree \(2j-2\) homogeneity give \(\int_{B_1}|D^2(r^jY_j)|^2\,dx=(j-1)\int_S|\nabla(r^jY_j)|^2\,dA\). The latter boundary integral is \((j^2+\Lambda_j)\int_SY_j^2\,dA\), which proves \eqref{eq:betabound}. In particular \(\beta_1=1\) and all \(j\ge2\) have eigenvalue at least two.

For \(\kappa>0\), put \(\gamma=1/\kappa\) and define
\[
 F(r)=\sum_{k=0}^\infty t_kr^{j+2k},\qquad t_0=1,\qquad
 t_k=\frac{\gamma t_{k-1}}{2k(2j+2k+n-2)} .
\]
The ratio test permits termwise differentiation on bounded radial intervals. The formula for the Laplacian of \(r^{j+2k}Y_j\) shows that \((\Delta-\gamma)(FY_j)=0\). Define three convergent positive sums
\[
 S_0=\sum_{k\ge0}t_k,\quad U=\sum_{k\ge0}2k(2j+2k-1)t_k,\quad
 W_0=\sum_{k\ge0}2k(j+2k-1)t_k.
\]
Let \(c=-j(j-1)/U\) and \(f(r)=r^j+c(F(r)-S_0r^j)\). Direct differentiation shows \(f(1)=1,\ f''(1)=0\), and \((\kappa\Delta^2-\Delta)(fY_j)=0\). For \(w=fY_j\), two integrations by parts give
\[
 a_0(w,v)=\int_{B_1}(\kappa\Delta^2 w-\Delta w)v\,dx+
 \int_S\big(\partial_\nu w-\kappa\partial_\nu\Delta w\big)v\,dA+
 \kappa\int_S D^2w(\nu,\nabla v)\,dA.
\]
The normal-normal Hessian term vanishes since \(f''(1)=0\). Its tangential component is \((f'(1)-1)\nabla_SY_j\). Integrating that component by parts on the sphere gives the scalar boundary output
\begin{align}
 \beta_j
 &=f'(1)+\kappa\big[\Lambda_j(f'(1)-1)-c\gamma F'(1)\big]\notag\\
 &=j+\frac{j^2(j-1)S_0+\kappa\Lambda_j(j-1)W_0}{U}.\label{eq:ball}
\end{align}
For the second line, use \(F'(1)=jS_0+\sum 2kt_k\), so the terms involving \(\sum 2kt_k\) cancel except within \(U-j\sum2kt_k=W_0\).
For any zero-trace \(v\) the displayed boundary pairing is zero, so \(w\) minimizes the energy among all extensions with the specified trace. The integrations by parts extend from smooth test functions to the Sobolev space by density. The extensions are mutually energy-orthogonal on different spherical modes, and span a dense subspace of the orthogonal complement of the zero-trace space: orthogonality to all of them implies that the trace, modulo constants, vanishes. This establishes the asserted spectral decomposition.

\begin{remark}[Evaluation of the ball coefficients]
Formula \eqref{eq:ball} also gives controlled evaluation for positive rational \(\gamma\). After truncation at \(k\ge1\), the successive term ratios for all three sums are bounded by
\[
 r_*=\frac{4\gamma}{2(k+1)(2j+2k+n)}.
\]
For \(k\ge1\), each ratio of successive linear factors in the polynomial weights is at most two, so their product is at most four, and the denominators of \(t_{k+1}/t_k\) increase. If \(r_*<1\), each omitted positive tail is bounded by its last retained term times \(r_*/(1-r_*)\). Thus rational upper and lower bounds follow from positive interval operations in \eqref{eq:ball}.
\end{remark}

\section{A cluster reduction without choosing eigenvectors}\label{sec:cluster}
To handle the multiplicity of the first \(n\) ball eigenvalues, we use the following elementary block estimate. Suppose that two bounded symmetric forms \(a,b\) on a Hilbert space have \(a,b\ge0\) and no common kernel. In a direct sum \(P\oplus Z\), \(\dim P=m\), write
\[
 a-zb=\begin{pmatrix}A(z)&C(z)^*\\ C(z)&D(z)\end{pmatrix}.
\]
Assume that \(D(z)\) is uniformly positive in a window \([l,h]\). Set \(W(z)=D(z)^{-1}C(z)\), \(S(z)=A(z)-C(z)^*W(z)\). Completing the square gives, for \(p\in P,\ v\in Z\),
\[
 (a-zb)[p+v]=S(z)[p]+D(z)[v+W(z)p].
\]
Thus the maximal dimensions of negative and nonpositive subspaces are exactly those of \(S(z)\). On any nonpositive subspace for \(a-zb\), the form \(b\) is positive definite, since a vector of zero \(b\)-mass must then have zero \(a\)-energy. By min--max, the number of nonpositive and negative directions of \(S(z)\) controls respectively the upper and lower bounds on the ordered eigenvalues. If \(S(l)\ge0\) and \(S(h)\le0\), the first \(m\) variational values lie in \([l,h]\). The next exceeds \(h\), when finite, since an \((m+1)\)-dimensional subspace meets \(Z\) and \(D(h)\) is uniformly positive while \(b\) is bounded.

One can further bound the cluster using the secant and tangent forms
\[
 \frac{h-z}{h-l}S(l)[p]+\frac{z-l}{h-l}S(h)[p]
 \le S(z)[p]\le S(c_0)[p]-(z-c_0)b[p-W(c_0)p]
\]
for \(c_0\in[l,h]\). The first follows because \(S(z)[p]\) is an infimum of affine functions in \(z\), and the second by testing with the minimizer at \(c_0\).

\begin{lemma}\label{lem:cluster}
Suppose within the above window, \(A=I-zM\), \(M\ge cI\), and for some symmetric \(G\),
\[
 \|C(z)^*D(z)^{-1}C(z)-G\|\le\eta.
\]
Then the first \(m\) values differ from the ordered generalized eigenvalues of \((I-G,M)\) by at most \(\eta/c\). In particular if
\[
 M=I+O(\epsilon),\quad D=D_0+O(\epsilon),\quad
 C=C_1+O(\epsilon \mathcal H),\quad \|C_1\|=O(\mathcal H),
\]
where \(D_0\) is uniformly positive and \(\mathcal H=O(\epsilon)\), then
\begin{equation}\label{eq:cluster}
 -\sum_{i=1}^m\log\mu_i
 =\log\det M+\operatorname{tr}(C_1^*D_0^{-1}C_1)
   +O_m(\epsilon \mathcal H^2).
\end{equation}
\end{lemma}
\begin{proof}
The Schur matrix is bounded between \(I-G-(z+\eta/c)M\) and \(I-G-(z-\eta/c)M\). Counting its negative and nonpositive directions proves the ordered bounds by testing just outside each comparison root; the window endpoints give the bounds whenever such a test lies outside the window. Also the endpoint signs ensure that any comparison root outside the window is within \(\eta/c\) of it. For the second assertion use the inverse difference identity to take \(G=C_1^*D_0^{-1}C_1\), \(\eta=O(\epsilon \mathcal H^2)\). The comparison product is \(\det(I-G)/\det M\). Since \(G=O(\mathcal H^2)\) and the roots stay bounded away from zero, taking logarithms and using \(-\log\det(I-G)=\operatorname{tr}G+O_m(\mathcal H^4)\) proves \eqref{eq:cluster}.
\end{proof}

\section{Uniform shape expansion}\label{sec:expansion}
For \(\Omega_u=\{r\theta:0\le r<1+u(\theta)\}\), set
\[
 a(v)=\int_{\Omega_u}(|\nabla v|^2+\kappa|D^2v|^2)\,dx,\qquad
 b_u(v)=\int_{\partial\Omega_u}(v-\bar v)^2\,dA .
\]
The quotient by constants has exactly the positive normalized eigenvalues \(\mu_i=R\lambda_{i,\tau}/\tau\) (or \(R\sigma_i\) in the ordinary case), and their product for \(i=1,\dots,n\) is \(\mathcal P\).

On the ball, let \(Z\) be the space of traces orthogonal to the degree-one spherical harmonics, modulo constants, and choose representatives with mean-zero boundary values. The ball energy \(a_0\) defines its Hilbert norm squared. By the divergence theorem and the ball Dirichlet spectrum,
\[
 \int_{B_1}\nabla v\,dx=0,\qquad b_0(v)\le\tfrac12 a_0(v)
 \quad (v\in Z).
\]
For \(\kappa>0\), Poincar\'e's inequality on each partial derivative also gives \(\|\nabla v\|_2\le C_n\|D^2v\|_2\), where these two norms are over the ball. All zero-trace directions are included in \(Z\).

Choose a fixed smooth radial cutoff \(\chi\) equal to zero near the origin and one near the boundary. Transfer \(Z\) by the pullback inverse of
\[
 \Phi(r\theta)=(1+\chi(r)u(\theta))r\theta.
\]
For small \(\epsilon\), this is a diffeomorphism, and both it and its inverse differ in first derivatives from the identity by \(O_n(\epsilon)\), with second derivatives \(O_n(\epsilon)\). Retain the affine functions \(p_i=x_i/\sqrt{\omega_n}\) as the complementary finite-dimensional block, so their Hessians continue to vanish. The resulting sum is direct and spans the quotient space: after pullback the projection matrix of these coordinates onto the first-harmonic space is a nonzero scalar times \(I+O_n(\epsilon)\).

On the transferred \(Z\),
\[
 a=a_0+O_n(\epsilon)a_0,\qquad b_u=b_0+O_n(\epsilon)a_0
\]
in the sense of form norms relative to \(a_0\). The change of variables for the gradient shows
\[
 \int_{\Omega_u}|\nabla(v\circ\Phi^{-1})|^2\,dx
  =(1+O_n(\epsilon))\int_{B_1}|\nabla v|^2\,dx.
\]
For \(\kappa=0\) this is the entire energy. For \(\kappa>0\), the transformed Hessian differs from the original one, in the pulled-back coordinates, by terms bounded by \(C_n\epsilon(|D^2v|+|\nabla v|)\). The zero-average gradient bound above gives \(\|\nabla v\|_2\le C_n\|D^2v\|_2\), hence
\[
 \int_{\Omega_u}|D^2(v\circ\Phi^{-1})|^2\,dx
 =(1+O_n(\epsilon))\int_{B_1}|D^2v|^2\,dx.
\]
Multiplying by \(\kappa\) only after this estimate and adding the gradient energy proves the uniform form bound. The mass estimate follows from the surface Jacobian \(1+O_n(\epsilon)\), the trace bound, and minimization over the constant defining the boundary mean. In the affine block the energy is exactly \(I\); by the exact centroid constraint its mass matrix is \(M=\omega_n^{-1}\int_{\partial\Omega_u}xx^t\,dA\).

\subsection{Off-diagonal terms}
Write \(r=1+u\) on the sphere and use the pulled-back boundary values of \(v\in Z\). The divergence theorem, the zero Hessian of each \(p_i\), and the formula \(\nu\,dA=(r^{n-1}\theta-r^{n-2}\nabla_Su)\,dA_S\) give
\begin{align*}
 a(p_i,v)&=\omega_n^{-1/2}\int_S v
       [r^{n-1}\theta_i-r^{n-2}(\nabla_Su)_i]\,dA_S,\\
 b_u(p_i,v)&=\omega_n^{-1/2}\int_S v\,r^n\theta_i
       (1+|\nabla_Su|^2/r^2)^{1/2}\,dA_S.
\end{align*}
Both zeroth-order terms vanish on \(Z\). Each mixed block is \(O_n(\mathcal H)\) in the dual of the \(a_0\)-norm, and Taylor expansion for \(|z-1|\le L_n\epsilon\) yields
\[
 C(z)=C_1+O_n(\epsilon \mathcal H),\qquad
 (C_1)_i(v)=-\omega_n^{-1/2}\int_S v(\theta_i u+(\nabla_Su)_i)\,dA_S.
\]
In fact the weight remainders are bounded in \(L^2(S)\) by \(C_n\epsilon \mathcal H\), using \(C^1\) smallness, and the trace inequality converts them to dual norm. The complement block is \(D_0+O_n(\epsilon)\), with \(D_0=(a_0-b_0)|_Z\ge a_0/2\). Since \(M=I+O_n(\epsilon)\), the affine terms \(I-zM\) dominate the \(O_n(\mathcal H^2)\) Schur corrections at the two endpoints \(z=1\pm L_n\epsilon\), for a fixed sufficiently large \(L_n\). The case \(\epsilon=0\) is the ball itself. Lemma \ref{lem:cluster} gives
\begin{equation}\label{eq:D}
 D=\log\det M+\operatorname{tr}(C_1^*D_0^{-1}C_1)
        +O_n(\epsilon \mathcal H^2).
\end{equation}

\subsection{The affine determinant}
In \eqref{eq:D}, the first term depends only on the affine boundary mass. We compute it using the volume and centroid normalization, before treating the complementary-mode correction.
Write \(\langle\cdot\rangle\) for spherical probability averaging. The volume equation \(\langle r^n\rangle=1\) gives
\[
 \langle u\rangle=-\frac{n-1}{2}\langle u^2\rangle+O_n(\epsilon \mathcal H^2).
\]
The centroid equation \(\langle r^n\theta(1+|\nabla_Su|^2/r^2)^{1/2}\rangle=0\) similarly gives \(\|u_1\|_2=O_n(\mathcal H^2)\): the linear part is \(n\langle u\theta\rangle\) and the integrated remainder is \(O_n(\mathcal H^2)\).
Expanding the affine mass matrix yields
\[
 M=n\left\langle r^{n+1}\theta\theta^t
       (1+|\nabla_Su|^2/r^2)^{1/2}\right\rangle
 =I+M_1+O_n(\mathcal H^2),\quad M_1=n(n+1)\langle u\theta\theta^t\rangle.
\]
The trace, using the volume equation, is
\[
 \operatorname{tr}(M-I)=\tfrac n2\langle (n+1)u^2+
                  |\nabla_Su|^2\rangle+O_n(\epsilon \mathcal H^2).
\]
Indeed the quadratic coefficient of \(r^{n+1}\) is \(n(n+1)/2\); after using the linear mean equation the remaining coefficient is \((n+1)/2\), before multiplication by \(n\). All cubic and derivative cross terms are bounded by \(C_n\epsilon \mathcal H^2\).

Only the mean and the second spherical harmonics occur in \(M_1\). The mean is of order \(\mathcal H^2\), so in \(\operatorname{tr}M_1^2\) only the pure degree-two part is needed up to \(O_n(\epsilon \mathcal H^2)\). Write \(u_2=\theta^tA\theta\), where \(A\) is symmetric and traceless. Rotational invariance gives the fourth-order probability moments
\[
 \langle\theta_i\theta_j\theta_k\theta_l\rangle=
 \frac{\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}+
       \delta_{il}\delta_{jk}}{n(n+2)}.
\]
The denominator follows by contracting the first and second index pairs and using \(|\theta|=1\). Hence \(\langle u_2\theta\theta^t\rangle=2A/[n(n+2)]\) and \(\|u_2\|_2^2=2\operatorname{tr}(A^2)/[n(n+2)]\). In the logarithmic determinant subtracting \(\operatorname{tr}M_1^2/2\) gives
\begin{equation}\label{eq:det}
 \log\det M=\frac n2\langle (n+1)u^2+|\nabla_Su|^2\rangle
      -\frac{n(n+1)^2}{n+2}\|u_2\|_2^2+O_n(\epsilon \mathcal H^2).
\end{equation}

\subsection{Response of the other modes}
The determinant term sees only the direct change of the coordinate mass matrix. The second term in \eqref{eq:D} accounts for the energy-minimizing response on the complement; its contributions can be summed mode by mode.
Set \(g=\nabla_Su+u\theta\), and let \(P_j\) project each component onto degree \(j\). By the ball decomposition, \(D_0\) has boundary energy \((\beta_j-1)\int_Sv_j^2\,dA\) on each allowed mode \(j\ge2\); the dual functional \(C_1\) is zero on the zero-trace space. Thus
\begin{equation}\label{eq:mixed}
 \operatorname{tr}(C_1^*D_0^{-1}C_1)
 =n\sum_{j\ge2}\frac{\|P_jg\|_2^2}{\beta_j-1}.
\end{equation}
The factor \(n\) is \(|S^{n-1}|/\omega_n\). The series is bounded by \(n\|g\|_2^2\) by \eqref{eq:betabound}. Write \(g=g_{\le1}+g_{\ge2}\) by applying \(\nabla_S+\theta\) to the corresponding projections of \(u\) (these vector contributions need not themselves have the original degrees). The volume and centroid conditions give \(\|g_{\le1}\|_2\le C_n(\|u_0\|_{H^1}+\|u_1\|_{H^1})=O_n(\mathcal H^2)\) and \(\|g\|_2=O_n(\mathcal H)\). The bilinear form associated to \eqref{eq:mixed} is bounded by \(n\|g\|_2\|h\|_2\), since \(\beta_j-1\ge1\) and the projections are orthogonal. Thus replacing \(g\) by \(g_{\ge2}\) changes the quadratic form by at most \(n\|g_{\le1}\|_2(2\|g\|_2+\|g_{\le1}\|_2)=O_n(\mathcal H^3)=O_n(\epsilon \mathcal H^2)\).

For \(l\ge2\), let \(U_l(x)=r^lu_l(\theta)\), a homogeneous harmonic polynomial. The vector
\[
 W=\theta u_l-\frac{\nabla U_l}{2l+n-2}
\]
on the sphere has components of degree \(l+1\): its extension \(xU_l-|x|^2\nabla U_l/(2l+n-2)\) is homogeneous and harmonic, because the Laplacians of its two terms are both \(2\nabla U_l\). We have
\[
 g_l=\nabla_Su_l+\theta u_l
 =\frac{l+n-1}{2l+n-2}\nabla U_l-(l-1)W.
\]
Here \(\nabla U_l\) has degree \(l-1\). Orthogonality and
\(\|\nabla U_l\|_2^2=l(2l+n-2)\|u_l\|_2^2\) show that
\[
 \|P_{l-1}g_l\|_2^2=\frac{l(l+n-1)^2}{2l+n-2}\|u_l\|_2^2,\qquad
 \|P_{l+1}g_l\|_2^2=\frac{(l-1)^2(l+n-2)}{2l+n-2}\|u_l\|_2^2.
\]
For distinct \(l,l'\) the unprojected vectors \(g_l,g_{l'}\) are orthogonal, since the radial and tangential parts are pointwise orthogonal and the respective scalar and gradient inner products vanish. Their degree decompositions have at most one common degree; therefore their inner product in that common degree also vanishes. Combining \eqref{eq:D}, \eqref{eq:det}, and \eqref{eq:mixed}, with the projection onto degree one excluded, gives \eqref{eq:dl}.

\section{The optimal local mode and sharp global exponent}\label{sec:sharp}
Equation \eqref{eq:dl} gives
\[
 d_2(\kappa)=\frac{n^2}{2(n+2)}
       \left(n+3+\frac2{\beta_3-1}\right).
\]
Since \(\beta_3\ge3\), one has \(d_2\le n^2(n+4)/(2(n+2))\). For \(l\ge3\), all additional terms in \eqref{eq:dl} are nonnegative, and \(d_l\ge n(n+1+\Lambda_l)/2\ge2n(n+1)\). The gap therefore controls \(1+\Lambda_l\) uniformly: \(d_l-d_2\ge c_n(1+\Lambda_l)\) for some \(c_n>0\). Absorbing the \(O_n(\epsilon \mathcal H^2)\) error in the high modes, with the squared mean and first-harmonic norms \(O_n(\mathcal H^4)\), gives the stronger bound
\[
 D\ge(d_2(\kappa)-C_n\epsilon)\|u\|_2^2+
 c'_n\sum_{l\ge3}(1+\Lambda_l)\|u_l\|_2^2 .
\]
Choose any nonzero symmetric traceless \(J\). For a small real parameter \(t\), the ellipsoids \(\exp(tJ)B_1\) have unit-ball volume and boundary centroid zero. Their radial functions satisfy \(u=t\theta^tJ\theta+O(t^2)\) in \(C^2\), so \(D/\|u\|_2^2\to d_2(\kappa)\) uniformly. This proves optimality in Theorem \ref{thm:local}.

For the same ellipsoids their symmetric difference from the centered ball, divided by its volume, is \(n|t|\langle|\theta^tJ\theta|\rangle+O(t^2)\), by polar integration, and is therefore comparable to \(|t|\). If \(E=-E\) is any central-symmetric domain, symmetry gives \(|E\triangle B_R(z)|=|E\triangle B_R(-z)|\). By the triangle inequality the distance between the two translated balls is at most twice this quantity. The symmetric difference of two balls of equal radius increases with the distance of their centers (integrate along parallel lines in the translation direction). Thus
\[
 |E\triangle B_R(0)|\le |E\triangle B_R(z)|+
  |B_R(z)\triangle B_R(0)|\le3|E\triangle B_R(z)|.
\]
Taking an infimum makes the Fraenkel asymmetry comparable to the centered asymmetry along the ellipsoids. Their deficit is \(O(t^2)\); the stability exponent two is therefore optimal for both asymmetries, at every fixed choice of the geometric and spectral parameters. This completes Theorem \ref{thm:global}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.


\begin{thebibliography}{9}
\bibitem{FX} F. Fang and C. Xia, \emph{Isoperimetric bounds for lower order eigenvalues}, Pacific J. Math. \textbf{317} (2022), 297--316; \href{https://arxiv.org/abs/2110.01869}{arXiv:2110.01869}.
\bibitem{ZTL} H. Zhang, Q. Tang and Y. Li, \emph{A sharp fixed-volume product inequality for the first \(N\) nonzero Steklov eigenvalues}, \href{https://arxiv.org/abs/2606.22571v2}{arXiv:2606.22571v2} (2026).
\end{thebibliography}
\end{document}